\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1.08in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={First repetitions and two sharp thresholds for factor complexity},pdfauthor={Trevor Cappallo}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\kk}{\mathcal C}
\newcommand{\ph}{\varphi}
\newcommand{\om}{\omega}
\title[First repetitions and factor complexity]{First repetitions and two sharp thresholds\\ for factor complexity}
\author{Trevor Cappallo}
\date{December 13, 2026. Revised December 16, 2026}
\begin{document}
\begin{abstract}
For numbers of irrationality exponent two we improve the lower
bound for $\limsup p(n)/n$ in every integer base from $4/3$ to
$\mathcal C=(21+5\sqrt2)/17$, where $p(n)$ counts distinct blocks
of $n$ digits. The optimal universal bound is $\mathcal C$ or $5/3$.
For infinite words let $R(n)$ count the length-$n$ factors seen
before the first repetition. Under \mbox{$\liminf R(n)/n\ge1$},
the two smallest values of $\limsup p(n)/n$ are exactly
$\mathcal C$ and $5/3$. Every such word below $5/3$ has a tail
obtained by replacing the letters of one explicit binary word by
fixed blocks. The minimum remains $\mathcal C$ under any fixed
eventual lower bound on $R(n)-n$ and rises to $5/3$ if this
difference tends to infinity. Binary words attain both minima.
\end{abstract}
\maketitle

\section{First repetitions and factor complexity}\label{intro}

How few distinct factors can an infinite word have if its first
$n$ factors of length $n$ must all be different for large $n$?

Let $x=x_0x_1\ldots$ be a one-sided infinite word over a finite
alphabet. Write $x[i,j)=x_i\cdots x_{j-1}$. For $n\ge1$ put
\begin{align*}
 p_x(n)&=\#\{x[i,i+n):i\ge0\},\\
 R_x(n)&=\min\{j>0:x[i,i+n)=x[j,j+n)\text{ for some }0\le i<j\}.
\end{align*}
Overlaps are allowed. Since the first $R_x(n)$ factors are distinct,
$R_x(n)\le p_x(n)$. Put
\[
 r(x)=\liminf_{n\to\infty}\frac{R_x(n)}n
 \qquad\text{and}\qquad
 \rho(x)=\limsup_{n\to\infty}\frac{p_x(n)}n .
\]
Define the substitution $\ph$, the binary word $\om$ and the constant
$\kk$ by
\begin{equation}\label{example}
 \ph(0)=100,\quad \ph(1)=1001,\qquad
 \om=\prod_{j\ge0}\ph^j(01),\qquad
 \kk=\frac{21+5\sqrt2}{17}.
\end{equation}
The product denotes concatenation, so $\om=01\ph(\om)$.

\begin{theorem}[The first two values]\label{main}
Among words with $r(x)\ge1$, the two smallest values of $\rho(x)$
are $\kk=1.651239\ldots$ and $5/3$. Both occur for binary words
with $r=1$, the first for $\om$. If $r(x)\ge1$ and $\rho(x)<5/3$,
then a tail of $x$ equals $\psi(\om)$ for a morphism $\psi$ taking
$0$ and $1$ to nonempty finite words.
\end{theorem}

\begin{theorem}[Fixed and diverging delays]\label{additive}
For each fixed integer $K\ge0$, the minimum of $\rho(x)$ subject
to $R_x(n)\ge n+K$ eventually is $\kk$. If $R_x(n)-n\to+\infty$,
the minimum is $5/3$, even if we also require $R_x(n)-n\ge f(n)$
eventually for a prescribed nonnegative $f(n)=o(n)$. Binary words
attain both minima.
\end{theorem}

\subsection*{A gap for digit expansions}
For an irrational number $\xi$ let $\mu(\xi)$ denote the supremum
of the $\tau$ for which $|\xi-p/q|<q^{-\tau}$ has infinitely many
solutions in reduced fractions with $q>0$. Write $x(\xi,b)$ for
the fractional digit string of $\xi$ in integer base $b\ge2$.
If two equal blocks occur early in this string, repeating the
digits between their starting positions gives a good rational
approximation. When $\mu(\xi)=2$ this forces $r(x(\xi,b))\ge1$.

\begin{corollary}[Digits of numbers of exponent two]\label{digits}
For every $\xi$ with $\mu(\xi)=2$ and every integer base $b\ge2$,
\[
          \rho(x(\xi,b))=\kk\qquad\text{or}\qquad
          \rho(x(\xi,b))\ge5/3 .
\]
In the first case a tail of $x(\xi,b)$ equals $\psi(\om)$ as in
Theorem~\ref{main}. The minimum over all such $\xi,b$ exists and
is either $\kk$ or $5/3$.
\end{corollary}

Thus the lower bound of $4/3$ in Bugeaud, Kaneko and Kim
\cite[Theorem 1.3]{BKK} increases to $\kk$ in every base.
The remaining question is whether any expansion of a number
of exponent two attains $\kk$.

\subsection*{What the delay detects}
We call $R_x(n)-n$ the \emph{delay}. The quantifiers in
Theorem~\ref{additive} matter. For each $K$ we can choose a different
word. Asking \emph{one} word to meet every fixed bound eventually
is exactly the condition that its delay tend to infinity.

For a concrete comparison, put ones at positions $2^k$ in a binary
word and at positions $2^k+k$ in a second word, for $k\ge1$,
with zeros elsewhere. Both words have $r=1$ and $\rho=5/3$.
In the first, two overlapping strings of zeros give
$R_x(2^k-2)\le2^k+2$. In the second the delay tends to infinity.
The quantity that distinguishes the examples is $2N_k-N_{k+1}$,
where $N_k$ is the position of the $k$th one. It is zero in the
first case and $k-1$ in the second. Lemma~\ref{sparse} explains
why it controls repetitions.

The smaller value $\kk$ has a different origin. The successive
blocks of $\om$ begin
\[
   01\ \big|\ 1001001\ \big|\ \ph^2(01)\ \big|\ \cdots .
\]
The lengths of $\ph^k(1)$ and $\ph^k(0)$ have ratio tending to
$\sqrt2$. Counting the factors at the scales where $p_{\om}(n)/n$
peaks gives $\kk$. More importantly, the particular prefix in
$\om=01\ph(\om)$ forces long matches even after a change of block
lengths. If $x[e,\infty)=\psi(\om)$ as in Theorem~\ref{main}, there
are arbitrarily long matches of length $n$ with second start $t$
satisfying
\[
                         t-n=e+|\psi(0)|.
\]
This identity connects Theorems~\ref{main} and~\ref{additive}. It bounds the delay
from above along a subsequence whenever $r(x)\ge1$ and $\rho(x)<5/3$.

\subsection*{Background}
The function $R_x$ is the initial non-repetitive complexity
introduced by Moothathu \cite{Mo} and studied by Nicholson and
Rampersad \cite{NR}. The shortest prefix containing a repeated
length-$n$ factor has length $n+R_x(n)$, so the exponent of
repetition in the convention of Bugeaud and Kim \cite{BK} is
$1+r(x)$. Bugeaud, Kaneko and Kim \cite[Theorem 1.4]{BKK}
proved that $r(x)\ge1$ implies $\rho(x)\ge4/3$.

The one-sided setting matters. A factor occurring just once can
postpone the first repetition, and the number of such factors
may grow with $n$. We must control the beginning of $x$ even
after we know the structure of the factors that recur infinitely
often. We assume neither recurrence nor uniform recurrence.

\subsection*{Proof strategy}
Section~\ref{attain} constructs the two examples. For the converse,
assume $r(x)\ge1$ and $\rho(x)<5/3$. Section~\ref{powers} first
rules out factors of unbounded exponent. In particular, the recurrent
factors form the language of a minimal subshift. At a length where
the factor count increases by one, a graph with two return loops
gives a decomposition into two types of blocks.

Sections~\ref{mark} and~\ref{rules} follow this decomposition as
the blocks grow. Each time the starting position of the decomposition
moves to the right, the discarded positions supply distinct
nonrecurrent factors. At the same time, extra right-special factors
increase the recurrent count. Estimating both contributions at the
same length leaves just seven types of step. The finite calculation
in Section~\ref{calc} forces an eventual two-step cycle. Reading
the successive discarded blocks recovers $\om$ in
Section~\ref{cycle}. Section~\ref{delay} then proves
Theorem~\ref{additive}.

Section~\ref{series} proves Corollary~\ref{digits}.
Section~\ref{erase} bounds factor complexity under finite-window
decoding with erasures. Section~\ref{rule} applies the delay
theorem to a three-letter observation of Rule~30.
Appendix~\ref{algorithm} specifies the finite calculation in
Section~\ref{calc}.

\section{Two extremal constructions}\label{attain}
Write $A=A_k=\ph^k(0)$, $B=B_k=\ph^k(1)$, of lengths $a=a_k$,
$b=b_k$. A prime denotes the next level. Then
\begin{equation}\label{ab}
 A'=BAA,\quad B'=BAAB,\qquad a'=2a+b,\quad b'=2a+2b.
\end{equation}
At level $k\ge1$ put
\[
 s=\sum_{i<k}(a_i+b_i)=a-1,\quad H=2s,\quad
 G=A_{k-1}B_{k-1},\quad g=|G|=b/2,\quad S=s-g.
\]
Thus $G$ is a suffix of $B$, and $\om[S,\infty)=G\ph^k(\om)$.
In particular $S'=s$. We have $a<b<2a$ and $b/a\to\sqrt2$
by \eqref{ab}.

\begin{lemma}\label{exact}
For each $k\ge1$,
\[
 p_{\om}(n)-n=
 \begin{cases}
 g+n-H-1,&H+1\le n\le H+a+g+1,\\
 a+b,&H+a+g+1\le n\le H'+1 .
 \end{cases}
\]
Also $R_{\om}(n)\ge n+1$ for $H<n\le H'$, with equality for
some $n$ in every such interval.
\end{lemma}
\begin{proof}
Any two right-infinite lists of $A,B$ agree for $H$ letters from
their starts. If the first types differ, the agreement ends there.
At level zero this is immediate. At the next level both types start $BAA$, after which a short block is followed by a new
block beginning with $B$, while the long block itself continues
with $B$. The common list is therefore $BAAB$, of length $2a+2b$.
After it, the short case has $A$ and the long case has $B$.
This proves the induction since $H'=H+2a+2b$. The last letters
of $A,B$ are distinct by \eqref{ab}.

A word of length $H+1$ starting at or after $S$ is determined
by the current type and offset in it, treating $G$ as part of
$B$. Thus $p_{\om}(H+1)\le S+a+b=H+1+g$.
We show that this bound is saturated.

A factor is called right special if it has two distinct following
letters. The word $\om$ is aperiodic. Indeed the starts of the
blocks in $\ph(\om)$ are exactly the positions beginning $100$,
since every zero belongs to a pair. Eventual periodicity would
give an eventual period in the decoded word at most one third
as large, contradicting the least eventual period. Thus at every
length there is a right-special word. Every right-special word of
length at least two in $\om$ ends in $1$, since the predecessor
of a zero determines its successor except at the initial zero.

Lift arbitrarily long such words by $\ph^k$ and append the
common $H$ letters. The resulting words are right special,
with final block $B$ just before the common part. A second
right-special word is $GA$ followed by the common part. Indeed
the initial $01$ at level $k$ has $G$ just before it, and $100$
also occurs. Here the last block before the common part is $A$.
Taking suffixes yields two different right-special words at each
length $H+1,\ldots,H+a+g$. Consequently the excess $p_{\om}(n)-n$
increases by at least $a+g$ up to $H'+1$. This is exactly
$g'-g$. The four binary pairs occur, so $p_{\om}(5)-5\ge2=g_1$.
Induction gives the stated formula and equality in all the
upper counts.

In particular, equal factors of length $H+1$ must start at
or after $S$ in identical types at identical offsets. Number the
blocks from zero, with block zero the partly visible $B$.
The list starts $B,A,B,B,A,A,B,\ldots$. Block six begins at
$H'+1$. For each possible pair among the first six blocks the
table gives the earliest second start $j$ and the length $L$ of
the match there. For block zero the first available offset is $g$.
The length follows by adding $H$ to the shared block list and
subtracting the starting offset.
\[
\begin{array}{c|c|c}
 \text{blocks}&j&L\\ \hline
 0,2&s+a+g&H+g\\
 0,3&s+a+b+g&H+g+a\\
 2,3&s+a+b&H+b\\
 1,4&s+a+2b&H+a\\
 1,5&s+2a+2b&H+a+b\\
 4,5&s+2a+2b&H+a
\end{array}
\]
In every row $L<j$, and a later offset increases $j$ while
decreasing $L$. The first row has $j=L+1$.
\end{proof}

The peaks occur at $n=H+a+g+1$. Hence $r(\om)=1$ and
\begin{equation}\label{val}
 \rho(\om)=1+\lim_k\frac{a+b}{3a+b/2-1}
          =1+\frac{1+\sqrt2}{3+\sqrt2/2}=\kk .
\end{equation}

\begin{lemma}\label{code}
Let $z$ be an infinite word and let $\psi$ replace letters by finite
blocks, possibly empty. Suppose that, uniformly over length-$m$
factors $w$ of $z$, $|\psi(w)|=\lambda m+o(m)$ with $\lambda>0$.
Then $\rho(\psi(z))\le\rho(z)$. In particular this holds for
$z=\om$ and every nonerasing $\psi$.
\end{lemma}
\begin{proof}
Write $d(c)=|\psi(c)|$ and $D_0=\max_c d(c)$. Fix
$0<\epsilon<\lambda$ and take $m=\lceil n/(\lambda-\epsilon)\rceil$.
For large $n$ the image of each length-$m$ factor covers $n$
letters even after deleting its first $D_0$ letters. Each output
$n$-word is specified by such a factor and an offset in the image
of its first letter. Thus
\[
               p_{\psi(z)}(n)\le \sum_{|w|=m}d(w_0),
\]
where sums run over distinct factors. For fixed $k$ and $0\le i<k$,
all but at most $i$ factors $w$ occur at offset $i$ in some
length-$(m+k)$ factor. Distinct $w$ give distinct extensions for
this fixed $i$. Averaging the resulting bounds gives
\[
       \sum_{|w|=m}d(w_0)
       \le kD_0+\sum_{|v|=m+k}\frac{|\psi(v[0,k))|}{k}.
\]
For sufficiently large fixed $k$ the summands are at most
$\lambda+\epsilon$. Letting $n$ tend to infinity and then
$\epsilon$ decrease to zero proves the inequality.

For $\om$ all long factors have the same limiting letter frequencies,
uniformly in their positions. Indeed the two columns of the
substitution matrix $\left(\begin{smallmatrix}2&2\\1&2\end{smallmatrix}\right)^k$,
normalized to have sum one, converge to the same vector by
diagonalization. For fixed $k$, apart from a bounded prefix and
two partial blocks, every factor is tiled by $A_k,B_k$.
Let the factor length and then $k$ tend to infinity.
\end{proof}

\subsection{The second value and a family of examples}

The word $\om$ has bounded runs of zeros. To attain the second
value we use arbitrarily long runs. The following count also gives
the examples needed for the prescribed delays in
Theorem~\ref{additive}. For general counts with distinct gaps
see Gheorghiciuc \cite{G}.

\begin{lemma}\label{sparse}
Let $z$ be the binary word whose ones occur precisely at the positive
positions $N_1<N_2<\cdots$. Suppose the gaps $G_k=N_{k+1}-N_k$
increase strictly and $N_{k+1}/N_k\to2$. Put
$\delta_k=N_k-G_k=2N_k-N_{k+1}$. Then $r(z)=1$ and
$\rho(z)=5/3$. More precisely, for large $k$ and
$G_k\le n<G_{k+1}$,
\[
 p_z(n)=n+N_{k-1}+2+\min(G_{k-1},n-G_k).
\]
If $\delta_k\to+\infty$ then $R_z(n)-n\to+\infty$.
\end{lemma}
\begin{proof}
The first two ones in a factor identify their gap and hence,
from their offsets, the start of the factor. For first ones at
$N_i,N_{i+1}$, with $2\le i\le k$, the start must be strictly
after $N_{i-1}$, at most $N_i$, and at least $N_{i+1}-n+1$.
There are exactly $\min(G_{i-1},n-G_i)$ choices. For $i<k$
the first term is smaller once $k$ is large, since
$G_{k-2}+G_{k-1}\sim3G_k/4$. The pair $N_1,N_2$ contributes
$N_1+1$ starts. Including the $n+1$ factors with at most one
$1$ gives the formula. Since $G_{k-1}\sim N_{k-1}\sim G_k/2$,
the ratio is largest, up to $o(1)$, at $n=G_k+G_{k-1}$,
where it tends to $5/3$.

Now let a repeated length-$n$ factor have second start $j$.
It has at most one $1$. If it consists of zeros between
$N_k$ and $N_{k+1}$, then
\[
           n<G_k,\qquad j-n\ge N_k-G_k=\delta_k .
\]
Otherwise write the second copy as $0^c1\,0^d$ with its one at
$N_k$. Its first copy uses an earlier one. Hence $c<G_{k-2}$
and $d<G_{k-1}$ for all large $k$, since even the prefix before
$N_1$ is then shorter than $G_{k-2}$. Thus
\[
 \begin{split}
 n&\le G_{k-2}+G_{k-1}-1,\\
 j-n&=N_k-2c-d-1
       \ge N_k-2G_{k-2}-G_{k-1}+2
       =\delta_{k-2}+2 .
 \end{split}
\]
In both cases $k\to\infty$ with $n$, proving the assertion about
diverging delay. In general $\delta_k=o(N_k)$. Whenever $j<n$,
the relevant $N_k$ is less than $2n$, so both estimates give
$j\ge n-o(n)$. Finally, the run of $G_k-1$ zeros following $N_k$
gives $R_z(G_k-2)\le N_k+2$. Since $G_k\sim N_k$, this proves
$r(z)=1$.
\end{proof}

Taking $N_k=2^k$ gives the second value in Theorem~\ref{main}.
For $N_k=2^k+k$ we have $\delta_k=k-1$. This proves the comparison
in Section~\ref{intro}. It remains to show that no other value below
$5/3$ is possible and to determine the form of every word attaining
$\kk$ under the repetition hypothesis.

\section{Long powers force the second threshold}\label{powers}
The following argument uses an indicator of disagreement with a
shift, in the spirit of the counts near periodic components in
\cite[Section 3.1]{OP}. For the rest of the proof assume
\begin{equation}\label{hyp}
          r(x)\ge1,\qquad \rho(x)<5/3 .
\end{equation}
Write $p=p_x$. At any scale $T\to\infty$, a match of length
$L=O(T)$ at $i<j$ implies
\begin{equation}\label{safe}
                     j\ge L-o(T).
\end{equation}
The bound is uniform for a fixed bound on $L/T$, by separating
bounded lengths from large ones. We may always truncate a match
before applying this estimate.

Let $X$ be the two-sided subshift whose language consists of the
recurrent factors of $x$, those occurring infinitely often.
It is obtained by taking limits about occurrences going to infinity.
At each length the directed graph of recurrent words, with recurrent
one-letter extensions as edges from prefix to suffix, is strongly
connected. Indeed one may follow $x$ after the last occurrence
of any exceptional edge. This graph cannot be a cycle since $x$
is not ultimately periodic. Its complexity $p_*(n)$ therefore
has nondecreasing excess $E(n)=p_*(n)-n\ge1$.

Write $s_x(n)$ for one plus the last start of a nonrecurrent
$n$-word, taking zero if there is none. Fix $\beta$ with
$\rho(x)-1<\beta<2/3$. For $s=s_x(n)>0$ the $s$ windows of
length $n+s-1$ at $0,\ldots,s-1$ are distinct and nonrecurrent.
The rightmost nonrecurrent $n$-word has a different offset in
each. Thus, as in \cite[Lemma 2.7]{BKK}, for large $n$,
\begin{equation}\label{lastocc}
            s+E(n)\le\beta(n+s),\qquad s+3E(n)\le2n .
\end{equation}
The second inequality follows by rearranging, and both hold
also for $s=0$.

\begin{proposition}\label{bounded}
The ratios $G/k$ for factors of $x$ of length $G+k$ and period
$k\ge1$ are bounded.
\end{proposition}
\begin{proof}
Suppose $G/k\to\infty$, and for each pair form
$z_i=\mathbf1_{\{x_i\ne x_{i+k}\}}$. A run of $G$ zeros begins at
$j\ge G-o(G)$ by \eqref{safe}. There must be recurrent copies
of $0^{\lfloor G/3\rfloor}$ in $z$, since otherwise
$s_x(\lfloor G/3\rfloor+k)\ge j$, contrary to \eqref{lastocc}.
The ones of $z$ are infinite.

\emph{Isolating the clusters.} Write $p_*^z$ for the recurrent counts of $z$. Its recurrent
graph at lengths well below $G/3$ contains the zero loop and
a nonzero excursion, by strong connectivity and recurrence of
a one. Its increments are at least one there. Choose $n$ with
$k=o(n)$, $n=o(G)$ and increment one. Indeed, between
$u=\lceil\sqrt{kG}\rceil$ and $4u$ some increment is one, since
$p_*^z(4u)\le p(4u+k)<7u$ for large $u$ and $p_*^z(u)\ge u+1$.
At length $n$ the graph consists of the zero loop and one
simple return path from $0^n$ back to itself. Both branching
vertices must be $0^n$. Hence after a finite prefix the ones
of $z$ occur in copies of a single word $w$ starting and ending
in one and separated by at least $n$ zeros. Its length $m$
satisfies $p_*^z(n)=n+m$, so $m<n$.

\emph{Bounding the cluster length.} Let $L$ be the least recurrent separating zero length capped at
$\lfloor G/8\rfloor$, using the cap if no finite length recurs.
Then $0^Lw0^L$ recurs and the recurrent language has only such
clusters separated by at least $L$ zeros. We claim
\begin{equation}\label{thin}
                        m\le L/7+o(L).
\end{equation}
If the cap is attained, $m=o(L)$. Otherwise the recurrent graph
at length $L$ again has just the zero loop and the path for $w$.
Each nonzero $L$-window sees at most one cluster. The original
length-$n$ path has distinct nonzero vertices which
locate the phase of any visible part of an excursion. Every nonzero
$L$-window contains such a vertex, which determines the alignment
of its cluster. Thus $p_*^z(L)=L+m$.

In the recurrent language $0^Lw0^L$ is right special. A separator
of length exactly $L$ occurs recurrently and so do longer strings
of zeros after $w$, since $0^{\lfloor G/3\rfloor}$ recurs and the
gaps leading into those runs begin after $w$. Its suffixes of
lengths $L+1$ to $2L+m$ are right special and different from the
all-zero words, which are also right special at these lengths.
Here $m=o(G)$ and $2L+m<G/3$ for large $G$. It follows that
\[
   E(2L+m+1+k)\ge L+2m-k ,
\]
since every recurrent factor of $z$ lifts to a recurrent factor of
$x$ with $k$ more letters. With $S=s_x(2L+m+1+k)$, \eqref{lastocc}
gives $S\le L-4m+o(L)$. Starting at $S$, the indicator follows
the length-$L$ graph. If it begins inside $w$ a full run of
$L$ zeros starts within $m$ places. If it begins among zeros,
their remaining length is at most $S+o(L)$ by \eqref{safe}
applied at $S,S+k$. Another full run then starts no later than
$2S+m+o(L)$. Therefore $L\le2S+m+o(L)$, proving \eqref{thin}.

\emph{Counting the initial windows.} We seek a length $2m\le N\le L$ at which many
initial windows are disjoint from the recurrent language.
For $j=O(L)$ the next one $v$ at or after $j$ satisfies
$v\le2j+o(L)$ by \eqref{safe}, since $k=o(L)$. Choose
$\eta\to0$ slowly enough that all these uniform errors and
rounding costs are $o(\eta L)$. Put
\[
          C=(2L-m)/3-2\eta L,
\]
and let $t$ be the last one at or before $C$ and $u$ the first
one after $C$. These exist for large $L$.

If $u-t\ge m$, put $v=t$. Otherwise put $v$ equal to the last
one at or before $u-m$. In both cases
$(C-m)/2-o(L)\le v\le C$. If the next one after $v$ is at
distance at least $m$, use
\[
                  N=\lceil 1.5v+0.5m+\eta L\rceil .
\]
For every $0\le j\le v$ let $i$ be the first one at or after $j$.
If $i+m\le v$ the window contains $i,v$. Otherwise
$j\ge(v-m)/2-o(L)$ and the next one after $v$ is at most
$2v+o(L)$, so the window contains that one and $i$.
If instead the next one after $v$ is closer than $m$, we are
in the second case with $v>u-2m$. Use $N=u+1+\lceil\eta L\rceil$.
Each window contains $v,u$.

In either case $2m\le N\le L$, $N-v\ge\eta L$ and
$v+m\ge 2N/3-o(L)$. For the first choice use
$v\ge(L-2m)/3-o(L)$ and \eqref{thin}. For the second use
$3m<C<u\le C+m$, so $N\le (2L+2m)/3-\eta L+2<L$.
Any repetition among the $v+1$ initial length-$(N+k)$ factors
of $x$ would give $v\ge N+k-o(\eta L)$ by \eqref{safe}.
Thus these factors are distinct. All are nonrecurrent because
the two indicated ones are separated by at least $m$ and
$N\le L$. On the other hand $0^Lw0^L$ supplies at least $N+m$
recurrent indicator words. Place the first one at each of the
$N$ offsets, include the zero word, and start inside $w$ after
its first letter in $m-1$ ways. The last group has distinct last
ones at offsets below $m-1$, distinguishing it from the first
group since $N\ge2m$. Hence $p(N+k)\ge N+m+v+1$, contradicting
\eqref{hyp}.
\end{proof}

\begin{corollary}\label{minimal}
The recurrent subshift $X$ is infinite and minimal.
\end{corollary}
\begin{proof}
It contains no periodic point by Proposition~\ref{bounded}.
If a minimal subsystem were proper, some recurrent word $u$
would be absent from it. Take arbitrarily long intervals
avoiding $u$ followed by its first occurrence. Varying the
offset of this occurrence gives $n-|u|+1$ length-$n$ factors
outside the subsystem, in addition to at least $n+1$ inside it
by Morse--Hedlund. This contradicts \eqref{hyp}.
\end{proof}

\section{Return words and the beginning of the input}\label{mark}
We need to follow two objects at once. On the recurrent subshift
$X$ we group successive return words into longer return words.
In the original word $x$ the same grouping may fail near the
beginning. We keep the first partially visible return word and
record where the decomposition can start. When this position moves
to the right, the factors left behind contribute to $p_x$.

\subsection{Two return gaps}
A marked description decomposes every point of $X$ into two kinds of
gaps, each carrying a fixed string of letters. A gap includes its left
endpoint and excludes its right endpoint. A particular word of length
$H$ begins exactly at the marks, the endpoints of the gaps. At a mark
$z$, the letters at $z-1$ and $z+H$ distinguish the incoming and the
outgoing type, respectively. We require these properties also for
arbitrary two-sided lists of the gaps. Marks starting identical
finite lists therefore agree for the total length of the list plus
$H$, including the case of an empty list.

Here is the standard starting construction, cf.\ \cite[Lemmas 3.12
and 3.13]{CP}. If $p_*(n+1)-p_*(n)=1$, the graph of $n$-words with
edges the $(n+1)$-words is strongly connected by minimality. It has
a unique vertex of indegree two and a unique vertex of outdegree
two, all other corresponding degrees being one. The forced path
from the former to the latter, possibly of length zero, spells a
word of length $H$ with $n\le H\le n+p_*(n)$. At length $H$ the
graph consists of two simple loops meeting at that word. The only path of $H-n$ edges \emph{ending} at that branch is the forced path, by
tracing backwards. The analogous statement holds for paths
beginning at the incoming branch. Thus only the forced word
branches at length $H$, on both sides, and both return loops occur.
Mark its starts. Any concatenation of the loops gives a path, and
the loops use different first and last edges. For lengths $a\le b$
of the two returns we have $p_*(H)=a+b-1$. At large scales
$a<H$ since $p_*(H)<5H/3$, and $a=b$ is impossible since a return of
length at most $H$ is determined by the common word and its length.

Call $D=a+b-H$ the deficit of a description. An $H$-word is determined
by its gap and offset, with the two zero offsets giving the same
word. Hence
\begin{equation}\label{base}
                    D\ge E(H)+1 .
\end{equation}
We always have $H\ge a$.  The common word has period $a$,
by comparing consecutive marks at distance $a$.
\subsection{An elementary step}
Call the gaps $P,Q$ in either order, of lengths $p,q$ respectively.
We use $p$ without an argument for a length. If the positive runs of
$Q$ between $P$'s all have length $d$ in gap symbols, group into
\begin{equation}\label{move}
 P,\ P Q^d,\qquad
 a'=p,\quad b'=p+dq,\quad H'=H+p,\quad D'=D+(d-1)q .
\end{equation}
Marks are the old starts of $P$. The word for $P$ followed by the
old common word forces such a mark, since its first $H$ letters
force an old mark and the letter at offset $H$ forces $P$.
The incoming old gap and the one just after $P$ distinguish the
new types. This proves the mark properties even for arbitrary new
lists. Both new types occur whenever $PP$ also occurs.

\subsection{The initial level}
Choose arbitrarily large $n$ with $p_x(n+1)-p_x(n)=1$.
Here we take the increment for the \emph{whole word}.
Its only right-special word is recurrent and both of its extensions
are recurrent. No recurrent $n$-word can be followed by a
nonrecurrent edge. Every $n$-word before $S=s_x(n)$ is therefore
nonrecurrent. All these words are distinct, as a repeated one would
have a deterministic continuation up to the recurrent graph, which
it enters at the same distance on both visits. Thus
$p_x(n)=S+p_*(n)$. The recurrent graph has increment one as
required above. Its two return lengths satisfy
$p_*(H)=p_*(n)+H-n$, since each length through $H$ has a unique
right-special word by tracing back the forced path. Put
\[
             T=a+b,\qquad W=S+D,\qquad D=T-H .
\]
Thus $W$ counts the discarded positions together with the deficit
of the recurrent description. At this first level $D=E(H)+1$ and $W\le\beta n+1$.
The tail from $S$ follows a path in the recurrent graph, so it
can be represented by the two return gaps, possibly starting
inside the first one. The path can be extended to the left in
the graph. Indeed
for $0\le j\le H-n$ a graph path of $j$ edges ending at the
outgoing branch is unique. Thus the number of paths of length
$H-n+1$ is $p_*(n)+H-n+1=p_*(H+1)$. All these paths occur
in the recurrent language.

\subsection{Retaining the first gap}
At every level keep an arbitrary gap list agreeing with $x$
from the cutoff $S$ onward, including the gap containing $S$
and all later ones. Let $l$ be the length of the first gap,
$g$ its remaining length including position $S$, and $y$ the
length of the next gap. Thus $0<g\le l$. Use $B$ for the long
type and $A$ for the short one. A regrouping without moving $S$
will preserve the retained list upon expansion. The first
strictly later mark can then only move rightward.

At a mark $z>S$ one can test the incoming gap, a list of total
length $I$ from that mark and the following gap, in the window
\[
                         [z-1,z+I+H+1).
\]
The marker locates the start in any occurrence in $X$, and the
distinguishing letters read off all the prescribed types.
In particular a forbidden list makes that window nonrecurrent,
even for a partly retained incoming gap. The second fact
is that we can account for \emph{all} the positions already
discarded. Keep a number $h$ with $0\le h\le g$ such that
\begin{equation}\label{paid}
 \text{every start }j<S\text{ has a nonrecurrent word of length }
                      H+h+2 .
\end{equation}
Initially take $h=0$. Without a move under \eqref{move}, take
$h'=\max(0,h-p)$. For a move to $z=S+g$ justified by a failed
test of length $H+I+2$, take $h'=\max(0,g+I-p)$. Indeed each
start from $S$ to $z-1$ now sees the whole forbidden window.
We verify $h'\le g'$ below. We will also keep $S\le H$.

\begin{lemma}\label{pos}
At every retained list we have
\[
            2W\ge b-o(T),\qquad W\ge g-a-o(T).
\]
If $l=y$, then $W\ge T-l+g-o(T)$. If $l\ne y$, then
\begin{equation}\label{mixed}
  W+g\ge l-o(T),\qquad
  \bigl(W\ge g-o(T)\quad\text{or}\quad W+g\ge T-o(T)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Consecutive marks, trimming the first comparison at $S$, give
\begin{equation}\label{trim}
          W\ge T-2l+g-o(T),\qquad W+g\ge T-y-o(T).
\end{equation}
If $l=b$, use period $a$ in the common word, first at $S$ and
then at the next mark, to get $W\ge g-a-o(T)$ and
$W+g\ge b-a-o(T)$. For equal types the first match extends
by $l$, proving the assertion and $2W\ge b-o(T)$ also when
$l=b$, by addition.

For different types the second comparison gives $W+g\ge l-o(T)$.
If $l=a$, addition of the two comparisons in \eqref{trim} gives
$2W\ge b-o(T)$. If the third gap has length $y$, the second
match extends by $y$, giving $W+g\ge T-o(T)$. Combining with
$W\ge g-a-o(T)$ suffices also for $l=b$. Otherwise the third
gap has length $l$. Compare $S,S+T$ for $g+H$ letters to get
$W\ge g-o(T)$. For $l=b$ addition to $W+g\ge l-o(T)$ finishes
the proof.
\end{proof}

\subsection{Counting right-special suffixes}
There is a unique left-infinite word all of whose finite suffixes
are right special in $X$. Existence follows by compactness and
uniqueness because two distinct such words would force complexity
increments at least two at every sufficiently large length.
At a marked level, this left-infinite word ends in the common word
with a definite incoming gap $P$. Indeed the gap lists in $X$ are
aperiodic and have right-special lists of every length. Appending
the common word to each such list gives a right-special word in
physical letters, by the outgoing-letter property. Take a limit
along a subsequence with the same final gap. In particular both
$PP$ and $PQ$ occur, where $Q$ is the other gap.

This is the right-special direction used in \cite{BKK}.
A right-special word of length $j$ which differs from the
length-$j$ suffix of that direction contributes at least one
to $E(j+1)-E(j)$.
When $Q^d$ occurs, $Q^{d-1}$ followed by the common word is right
special for $d\ge2$. Take the first and last $d-1$ copies.
Put
\[
                 L=(d-1)q,\qquad N=H+L,\qquad M=\max(b,N).
\]
The extra right-special suffixes have lengths in $(H,N]$.
They agree with the infinite direction for exactly the last
$H$ letters, by the incoming $Q$ in place of $P$. Hence they
are distinct from the contributions of any earlier level,
even when the length intervals overlap. This counts $L$ units
of excess, precisely $D'-D$. As $N=b'-D<b'$ and long lengths
increase, we have throughout the induction, before and after
including the current interval respectively,
\begin{equation}\label{count}
 E(m+2)\ge D-1\quad(m\ge\max(b,H_0)),\qquad
 E(m+2)\ge D+L-1\quad(m\ge M).
\end{equation}
Here $H_0$ denotes the initial marker length. The same reasoning
applies to any extra branch ending with incoming $Q$.
The second bound also holds if the current interval has only
just been found and the step is not yet known to be legal.

All component lengths at a level are comparable to $T$.
Indeed $D\le\beta b+O(1)$ once $b\ge H_0$, and before this
$D\le\beta H_0+O(1)$ by the first bound. Thus $H$ is at least a
fixed fraction of $T$, and $H/a$ is bounded by
Proposition~\ref{bounded}. Also $L=O(T)$ by the second bound
since $M\le T+L$. These bounds hold uniformly over an arbitrary
finite sequence of legal steps. We use $o(T)$ across any fixed
number of levels, always with the initial level tending to infinity
or with the current level tending to infinity in a fixed construction.

Here are two forms of the counting inequality. At any length
$m+2$ with $m\ge H+h$, all starts before $S$ are nonrecurrent
and distinct, by \eqref{paid}, $S\le H$ and \eqref{safe}. If
necessary one can add $o(T)$ letters to make the distinctness
strict. Hence \eqref{count} gives
\begin{equation}\label{normal}
       W+L\le\beta\max(b,H+h,H+L)+o(T).
\end{equation}
If a test with $I\le L$ fails at $z=S+u>S$, take $m=M+u$.
Every start before $z$ is now nonrecurrent since $u\ge g$.
We also have $z\le s_x(H+I+2)=O(T)$ by \eqref{lastocc}
and $z\le m$. Thus
\begin{equation}\label{fail}
        W+u+L\le\beta(M+u)+o(T).
\end{equation}
This charge for the whole discarded prefix is central to the
proof. Using the last forbidden occurrence in isolation loses
the contribution from the earlier starts.

In the next sections we use homogeneous inequalities at large
levels. To specify the convention precisely, divide all lengths
in any proposed sequence of exceptions by the input $T$,
pass to a convergent subsequence and retain the same letters
for the limits. Gap types and discrete choices can be held fixed.
Inequalities from matches become weak, even if a remaining
length $g$ tends to zero after normalization. In contrast,
replacing $\beta$ by $2/3$ in either cost bound gives a
\emph{strict} inequality, since the charged scale is bounded
below. Thus \eqref{fail} gives
\begin{equation}\label{charge}
        3W+u+3L<2M,\qquad
        3W+u+L<2T-2D\quad\text{if }M=N .
\end{equation}
Contradictions with this convention exclude exceptions at all
sufficiently large levels. The same argument applies to any
fixed number of consecutive steps by the uniform comparability.

\section{Which regroupings are possible?}\label{rules}
We first analyze a level of the recurrent system at which the
positive $Q$-runs between $P$'s all have a single length $d$.
We next exclude all other levels. Minimality ensures bounded
runs at any fixed level, as both gaps are recognizable by
finite windows and both occur.

\begin{lemma}\label{jumps}
In the single-length case the step \eqref{move} is possible
on the input. Either keep $S$ or move it to $S+g$. In the latter
case exactly one of the following forms occurs.
\begin{enumerate}
\item $d=1$. The first two retained gaps are $QQ$, and
$W\ge p+g$ in normalized limits.
\item $d=2$. The list begins $PQP$, and
$W+g\ge p$, $W\ge g$, $W\ge q-p+g$ in normalized limits.
\end{enumerate}
In both cases $g'=q$, the output gap containing $S+g$ is long,
and \eqref{fail} holds with $u=g$. At every level after the
initial one we have $W<b$ in normalized limits. In particular
the first form requires $p=a$ there.
\end{lemma}
\begin{proof}
It is enough to test for $Q^{d+1}$ and $PQ^iP$ with
$1\le i<d$, including the first partly visible gap.
For the first, use the second $Q$ as the test mark with
$I=(d-1)q=L$. For the second use the first $Q$ with $I=iq$.
All tests involve only letters at or after $S$. If all pass,
a possible initial run of at most $d$ copies of $Q$ can be
completed to $PQ^d$ on the left. No retained list ends with
infinitely many copies of a single type.

Use the limit convention above and write $W_z=W+u$. At a test
for $Q^{d+1}$ with a full preceding $Q$, agreement through $d$
gaps gives $W_z\ge T+dq$. But
$2W+W_z+3L<2M$ by \eqref{charge} and $2W\ge b$.
For $M=b$ this is impossible, and for $M=N$ it gives
$b+T+dq+L<2T$, also impossible since $q\ge a$.
So the first $Q$ is partial. Its comparison with the second
gives $W\ge p+L+g$. For $d\ge2$ this implies $W\ge T$,
which will be excluded by our induction. For $d=1$ we get
the first asserted form.

At a test for $PQ^iP$ the $Q$-run and the common word give
$W_z\ge p+(i-1)q$ by comparing at $z,z+q$. If the preceding
$P$ is not the first retained gap then $u\ge g+p$. For $M=b$ this
contradicts $3W+u+3L<2b$, since $L\ge q$.
For $M=N$ it gives $3W+g<T-2D$. Hence $W<a$ from
$2W\ge b$. The first two gaps must differ by Lemma~\ref{pos},
so $W+g\ge l\ge a$. Now $3W+g\ge b+a=T$, impossible.
If it is the first gap, possibly visible in full, the list starts $PQP$.
The bounds in the second form follow from Lemma~\ref{pos},
\eqref{trim} and the match at $S,S+T$.
In particular $W_z\ge p$. This rules out $M=b$, since
$2W+W_z+3L\ge b+p+3q>2b$. For $M=N$ we have
$b+p+L\le2W+W_z+L<2T-2D$, giving $L<2q$ and forcing $d=2$.

Thus every failure involves the very first gap. Moving to
the second gap removes that failure and leaves no further
one. In both cases the retained $Q$ is the last one in its
completed output gap, giving $g'=q$. The update of
\eqref{paid} with $I=L$ has $h'=\max(0,g+L-p)\le q$,
since $g\le q$ in the first form and $g\le p$ in the second.

For the induction bounds, initially $W\le(2/3)H<T$.
After a move we have $W_z<T$. Indeed for $M=b$ use $2W\ge b$
in \eqref{charge}. For $M=N$ in the first form use
$2W\ge W_z+p$, giving $W_z<T-p/2$. In the second form use
$2W\ge b$ and $L=q$ to obtain $W_z<2T-b-q\le T$.
In fact these strict bounds have a uniform margin from
$\beta<2/3$. Hence $S'=W_z-D\le H$ and $W'=W_z+L<b'$.
Without a move $S'=S$ and $b'-W'=T-W$.
This proves the bounds uniformly. Indeed the previous $W\le b$
gives $T-W\ge a$, a fixed positive fraction of $T$, and the
initial bound has a fixed margin as well. Formally one can
take the first failure of the induction for arbitrarily high
starting levels and pass to limits there. This uses only $W\le b$
at the preceding noninitial levels. The resulting strict bound
$W<b$ also excludes a first-form move with $p=b$.
\end{proof}

\begin{lemma}\label{double}
There cannot be two different positive $Q$-run lengths at any
sufficiently high level of this construction.
\end{lemma}
\begin{proof}
If $i<j$ occur, $PQ^i$ followed by the common word is right
special. It contributes extra suffixes of lengths $H+1$ through
$H+p+iq$ as in \eqref{count}. In particular it supplies $T$
extra words. Since $h\le g\le b$, at length $H+T+2$ we can also
charge $S$. This gives
\begin{equation}\label{two}
                 3W+2D<T,\qquad W<a ,
\end{equation}
where the second assertion uses $2W\ge b$. A branch of length
at least $T+a$ beyond $H$ is impossible, since the same count
at $H+T+a+2$ gives $3W+2D<T-a=b$.
In particular $i=1$. In this proof we describe a list as right
special when it occurs with both next types in the gap system.

The maximum $Q$-run length is two. Otherwise $QQ$ is right
special in addition to $PQ$. Their suffixes beyond $H+q$
are distinct by the incoming letter before the last $Q$.
Up to $H+T$ this gives at least $a$ further words, impossible
by the count at $H+T+2$. Likewise $PP$ and $QP$ cannot both
be right special. Their distinct suffixes beyond $H+p$ would
give at least $a$ more words besides the infinite direction,
and end in a different incoming gap from $PQ$.
If $QP$ were deterministic it would be followed by $P$,
since $PP$ occurs. Then $PQ$ would always be preceded by $P$,
making $PPQ$ right special, again too long. Thus $PP$ is
deterministic, necessarily followed by $Q$. Both symbols have
runs of lengths one and two. Neither $PPQ$ nor $QPQ$ can be
right special by the length bound. It follows that the length
of each $Q$-run is determined by the preceding $P$-run length,
and the two lengths are related by a permutation of $\{1,2\}$.

No test with $I\le T$ can fail in the retained list. Indeed
apply \eqref{fail} with the extra interval of length $T$ above.
It gives $3W+g+2D<T$, whereas $W<a$ forces a mixed initial
pair and $3W+g\ge b+l\ge T$ by Lemma~\ref{pos}. This tests both
triples $PPP,QQQ$ and the forbidden continuations after
$PPQ,QPQ$ at the second symbol of the list being tested.
An initial run can be filled in on the left. In particular a
single initial $P$ can be made the last of one or two copies
according to the following $Q$-run.

Regroup at the last $Q$ before a $P$. The two new gaps are
$QP^\alpha Q^{\gamma-1}$ where $(\alpha,\gamma)$ are the two
allowed run pairs. The new marker is $QP$ followed by the old
common word. The incoming letter distinguishes $\gamma$ of the
previous pair and the outgoing letter distinguishes $\alpha$ of
the present pair. This works in arbitrary new lists. Denote
the new parameters by subscript 1. We have
\[
 H_1=H+T,\quad T_1=3T,\quad D_1=D+T,\quad W_1=W+T,\quad
       T\le a_1\le b_1\le2T,\qquad h_1=0.
\]
The extra interval ends at $H_1$, so its entire cost is available
at every subsequent test, including when $H_1>b_1$.

At this new level two different positive lengths are impossible
by the first inequality of \eqref{two} itself. For a single
length $d_1\ge2$ the cost \eqref{normal} gives
$3(W_1+L_1)<2\max(b_1,H_1+L_1)$, with $L_1\ge T$ and
$H_1\le2T$, which is impossible. For $d_1=1$ without a move
we would need $W_1\ge T_1/2$ at the output by Lemma~\ref{pos},
contrary to \eqref{two}. With a move \eqref{charge} gives
$2W_1+W_{\rm out}<4T$, also impossible since $W_1\ge5T/4$
and $W_{\rm out}\ge3T/2$. Lemma~\ref{jumps} applies at this
auxiliary level because $W_1<b_1$ and all old contributions
are available at $H_1$. This excludes the proposed level.
\end{proof}

\section{The finite calculation}\label{calc}

We now have an infinite sequence of steps \eqref{move}. A step
is short if $p=a$, long if $p=b$. There are infinitely many
long steps since otherwise $a$ stays fixed while $H$ increases,
contradicting Proposition~\ref{bounded}.

Here we give the entire finite elimination used in the proof.
In a normalized block of consecutive steps a state is a tuple
$(a,b,D,W,g,h)$ together with a flag indicating whether the
gap containing $S$ is $A$ or $B$. Write $l$ for its length.
Use the following necessary conditions, which need not be
sufficient for the existence of a word.
\begin{equation}\label{state}
 \begin{gathered}
 0<a\le b,\quad 0\le D\le W<b,\quad 2W\ge b,\quad
 0\le h\le g\le l,\quad W+a\ge g .
 \end{gathered}
\end{equation}
The names $A,B$ and the choices of $P,Q$ retain their types
even if their lengths agree in a limit. We use seven symbols.
\[
\begin{array}{c|cccl}
  &P&Q&L&\text{cutoff}\\ \hline
 \mathrm{s}&A&B&0&\text{unchanged}\\
 \mathrm{l}&B&A&0&\text{unchanged}\\
 \mathrm{S}&A&B&q\text{ or }\ge2q&\text{unchanged}\\
 \mathrm{L}&B&A&q\text{ or }\ge2q&\text{unchanged}\\
 \mathrm{j}&A&B&0&QQ\\
 \mathrm{u}&A&B&q&PQP\\
 \mathrm{v}&B&A&q&PQP
\end{array}
\]
The two alternatives for positive $L$ deliberately relax the
integrality of $L/q$. In all cases
\[
       a'=p,\quad b'=a+b+L,\quad D'=D+L,\quad H=a+b-D.
\]
Let $f=g'$ in the following rules.

\subsection*{Unchanged cutoff}
Impose
\begin{equation}\label{plain}
 W'=W+L,\quad h'=\max(0,h-p),\qquad
        3(W+L)<2\max\{H+L,b,H+h\}.
\end{equation}
The initial pair and the output flag are constrained by the
following exhaustive alternatives. The letters in the last
column denote the new types.
\[
\begin{array}{c|c|c}
 \text{first pair}& f &\text{output flag}\\ \hline
 PP&g&A\\
 PQ&g+q+L&B\\
 QP&g&B\\
 QQ&g+q\le f\le g+L&B
\end{array}
\]
For equal types require that the first is $B$ and $W\ge a+g$.
For $QQ$ also require $L>0$ and $W\ge p+f-q$.
For different types require
\[
      W+g\ge l,\qquad W\ge T-2l+g,\qquad
      (W\ge g\ \text{or}\ W+g\ge T).
\]
For $PQ$ with $L>0$ additionally require $W+g\ge p+L$.
Indeed the $Q$-run begins at $S+g$ and has $d$ copies,
giving a match at $S+g,S+g+q$ of length $H+L$. For $QQ$
the initial match at $S,S+q$ has length $H+f-q$.
The other conditions follow from Lemma~\ref{pos} and
\eqref{normal}. For $QQ$ the interval for $f$ again allows
more than just the integral possibilities.

\subsection*{Moved cutoff}
The new flag is $B$. By Lemma~\ref{jumps} and \eqref{charge},
\begin{equation}\label{moved}
 \begin{gathered}
 W'=W+g+L,\quad f=q,\quad h'=\max(0,g+L-p),\\
                 3(W+L)+g<2\max\{H+L,b\}.
 \end{gathered}
\end{equation}
For $\mathrm j$ require first pair $QQ$, $W\ge p+g$ and
$W+g\ge b-a$ by period $a$ at the next mark.
For $\mathrm u,\mathrm v$ require first pair $PQ$, $W+g\ge p$,
$W\ge g$ and $W\ge q-p+g$. There is one further condition on
the \emph{second} output type.
\begin{equation}\label{four}
  \text{second output type is }A\qquad\text{or}\qquad W\ge g+q .
\end{equation}
Indeed if the second output type is $B= P Q^2$ in the new
alphabet, the original list begins $PQPQ$. The match at
$S,S+T$ has length at least $g+q+H$. This proves \eqref{four}.
The restriction is read against the initial pair in the next
transition. For a last transition one can leave that pair free.

\begin{lemma}[Finite elimination]\label{finite}
Under \eqref{state} at every state including the last, with
the transitions just specified, the following three sets are empty.
\begin{enumerate}
\item Five transitions starting $\mathrm{LL}$ with third
transition different from $\mathrm L$.
\item Seven transitions containing no $\mathrm{LL}$, starting
$\mathrm{vl}$, for which transitions three and four do not form
$\mathrm{vl}$.
\item Eleven transitions starting with a long step and containing
neither $\mathrm{LL}$ nor $\mathrm{vl}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We give a reproducible rational calculation. Appendix~\ref{algorithm}
details the integer operations. Start with each first flag and
intersect with \eqref{state}. Branch successively on the table,
the first pair, and the indicated inequalities, keeping only
nonempty cones. Filter the symbols as in each of the three
statements, rejecting a forbidden pair as soon as its second
letter is chosen. The counts of surviving branches after $i$
transitions, retaining overlaps, are
\[
\begin{array}{c|rrrrrrrrrrrr}
 i&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 1&2&20&15&14&10&0&-&-&-&-&-&-\\
 2&2&2&3&6&7&15&7&0&-&-&-&-\\
 3&2&33&73&134&252&262&140&28&8&6&2&0
\end{array}
\]
All three final counts vanish. This is an exhaustive calculation
with homogeneous linear constraints. No bound on the integer
lengths or period of a candidate word is used.
\end{proof}

\begin{proposition}\label{forced}
Eventually the actual sequence of steps repeats $\mathrm{vl}$.
\end{proposition}
\begin{proof}
The exclusions in Lemma~\ref{finite} apply to all sufficiently
late blocks. Otherwise normalize a sequence of counterexamples
at their first states as above, fixing the finite sequence of
types and branches. The strict costs follow from the common
$\beta<2/3$. If $\mathrm{LL}$ occurs sufficiently late,
the first exclusion forces $\mathrm L$ forever.

In that case the cutoff is fixed, $h$ eventually vanishes,
and $W=D$ in normalized limits. Now $2D\ge b$ and $L\ge a$.
If $b\ge H+L$, \eqref{plain} gives $3(D+L)<2b$ and $L<b/6$,
so $a'/b'=b/(a+b+L)>3/4$. If $b<H+L$, we have
$5D+L<2a+2b$, forcing $a>b/2$ and $L=a$.
This gives $1/3\le a'/b'<1/2$. No input ratio in
$[1/3,1/2]$ satisfies either alternative. Three successive
$\mathrm L$ steps in a normalized limit are therefore impossible.
Thus eventually $\mathrm{LL}$ is absent. Since there are
infinitely many long steps, the third exclusion now forces
$\mathrm{vl}$ arbitrarily late. From any sufficiently late such
pair the second exclusion forces $\mathrm{vl}$ forever.
\end{proof}

\section{Reading the forced cycle}\label{cycle}
At the start of $\mathrm{vl}$ write the gaps as $A,B$.
The $\mathrm v$ step takes them to $B,BAA$ and moves the
cutoff to the start of the single retained $A$ in the initial
$BAB$. This $A$ is the last part of a completed $BAA$.
The $\mathrm l$ step gives $BAA,BAAB$. At the next
$\mathrm v$ the first gap must be long. Thus the portion
from the moved cutoff to the end of this long gap is exactly
$AB$. In particular if subscripts $k$ now count whole cycles,
then, after the first cycle,
\[
           g_k=b_k/2,\quad
           D_{k+1}=D_k+a_k,\quad S_{k+1}=S_k+g_k ,
\]
with lengths as in \eqref{ab}. Between successive moved cutoffs
we read $A_kB_k$. This gives a tail $\psi(\om)$ with
$\psi(0)=A_0,\psi(1)=B_0$. Since finite prefixes change
$p(n)$ by at most a constant, Lemma~\ref{code} gives
$\rho(x)\le\kk$.

Finally $a_k/b_k\to1/\sqrt2$, $b_{k+1}/b_k\to2+\sqrt2$ and
$D_k/b_k\to1-1/\sqrt2$, the last limit by summing the $a_i$
or taking successive differences. At each $\mathrm v$,
$L=a_k$ and eventually $M=H_k+a_k$. Use \eqref{fail} at
$u=g_k$ and $W_k\ge b_k/2-o(b_k)$ to obtain
\[
       \beta\ \ge\ \frac{1+1/\sqrt2}{\sqrt2+1/\sqrt2+1/2}
                  =\kk-1 .
\]
Since $\beta$ can be arbitrarily close to $\rho(x)-1$, this
gives $\rho(x)\ge\kk$ and hence equality. Together with the
two constructions in Section~\ref{attain}, this completes the proof
of Theorem~\ref{main}.\qed

\section{Bounded and diverging delays}\label{delay}

The distinction between the two smallest values of $\rho$ can be
detected at an additive scale. We first revisit the first row of the
table in Lemma~\ref{exact}. A frequency estimate would lose the
constant needed here.

\begin{lemma}\label{cancel}
Suppose a tail of $x$, starting at $e$, equals $\psi(\om)$ for
a nonerasing block map $\psi$. There are matches of unbounded lengths
$n$ at positions $u<t$ with $t-u\to\infty$ and
\[
                         t-n=e+|\psi(0)|.
\]
\end{lemma}
\begin{proof}
Use $A_k=\psi(\ph^k(0)), B_k=\psi(\ph^k(1))$ and the same lower-case
notation for lengths as in \eqref{ab}. At level $k\ge1$ set
\[
 C=\prod_{j<k}A_jB_j,\quad G=A_{k-1}B_{k-1},\quad
 s=|C|=a-a_0,\qquad g=|G|=b/2 .
\]
The length identities follow from \eqref{ab}. Any two infinite
lists of $A,B$ agree for at least $2s$ letters, by induction from
level zero. At the next level both beginnings give $BAAB$ followed
by a level-$k$ list. Now $G$ is a suffix of both $C$ and $B$,
and the coded tail begins $CABB\cdots$. Comparing the suffix $G$
of $C$ with that of the first displayed $B$ gives a match of length
$n=g+2s$ at
\[
                  u=e+s-g,\qquad t=e+s+a+b-g .
\]
Thus $t-n=e+a_0$ and $t-u=a+b\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{additive}]
If $R_x(n)-n\to\infty$, then $r(x)\ge1$ and the preceding lemma
excludes the exceptional alternative in Theorem~\ref{main}. Hence
$\rho(x)\ge5/3$.

For a constant delay $K\ge0$, prepend $h=K+3$ copies of $1$ to
$\om$. Its complexity ratio is unchanged. There is no $111$ in
$\om$, and $\om$ starts with $0$. Thus in a match of length $n>h+5$
at $i<j$ the earlier start satisfies $i\ge h-2$. Otherwise the
initial run of ones in this factor would identify its position.
If $i\ge h$ use Lemma~\ref{exact} directly. For $i<h$, trim
$h-i$ letters from each copy and use the lemma in $\om$ to get
$j-i\ge n-(h-i)+1$. This gives $j\ge n+h-3=n+K$.

To prescribe a lower bound $f(n)=o(n)$, choose the positions
of successive ones as in Lemma~\ref{sparse}, shortening the
doubling step by
\[
       \delta(N)=\left\lceil \sqrt N+
                    \max_{1\le j\le4N} f(j)\right\rceil .
\]
Here $\delta(N)=o(N)$ and $\delta(N)\to\infty$. Choose $N_1$
so large that $\delta(N)\le N/4$ whenever $N\ge N_1$, and put
\[
              N_{k+1}=2N_k-\delta(N_k)\qquad(k\ge1).
\]
The gaps $G_k=N_k-\delta(N_k)$ increase strictly, since
$G_{k+1}\ge3N_{k+1}/4\ge21N_k/16>G_k$.
Also $N_{k+1}/N_k\to2$.

The lemma gives $\rho=5/3$ and a diverging delay. Its two
estimates give the prescribed bound as well. For a second copy
consisting of zeros we have $n<G_k<N_k$, so
$j-n\ge\delta(N_k)\ge f(n)$. For a second copy containing one
$1$ we have $n<G_{k-2}+G_{k-1}<4N_{k-2}$, so
$j-n\ge\delta(N_{k-2})+2\ge f(n)$. This proves the theorem.
\end{proof}

\section{Digit expansions and irrationality exponent two}\label{series}

\begin{proof}[Proof of Corollary~\ref{digits}]
Put $x=x(\xi,b)$ and suppose $\mu(\xi)=2$.
A match of length $n$ at $i<j$ gives a rational by repeating
$x[i,j)$ after the first $i$ digits, preserving the integer part.
It agrees through $j+n$ digits. Its denominator is bounded by
$b^i(b^{j-i}-1)<b^j$ and its error by $b^{-j-n}$. Having
$j\le(1-\eta)n$ infinitely often for some $\eta>0$ would give
infinitely many distinct approximants of exponent at least
$1+1/(1-\eta)>2$. Indeed the errors tend to zero and $\xi$ is irrational.
Thus $r(x)\ge1$. Theorem~\ref{main} gives both the gap and the
description of a tail in the equality case.

Take the binary fractional digits of
$\sum_{k\ge1}2^{-2^k}$, whose irrationality exponent is two by the
bounded partial quotients result of Kmo\v{s}ek and Shallit, recalled
in \cite[Section 2]{BKlog}. The ones occur at positions $N_k=2^k-1$, numbering
the first digit zero. Lemma~\ref{sparse} gives $\rho=5/3$.
If any expansion under consideration has smaller $\rho$, it
attains $\kk$. Otherwise the binary example attains the minimum.
\end{proof}

\subsection*{The remaining endpoint}
The proof above uses only the word classification, the sparse
example and the link between a repetition and a rational
approximation. To distinguish the two possible minima, one
would like to know which block images of $\om$ have exponent
two. A separate result \cite[Theorem 1.1]{C} shows that all
irrational values obtained from these images in all bases have
the same irrationality exponent as
\[
                         \xi_\om=\sum_{i\ge0}\om_i2^{-i-1}.
\]
Consequently the smaller minimum occurs precisely when
$\mu(\xi_\om)=2$. Theorem~\ref{main} supplies the example in
that case. The equality remains open.

\section{Decoding with erasures}\label{erase}

A finite-window decoding of width $w$ assigns a finite string to
each length-$w$ factor. Read successive windows one place apart
and concatenate their outputs, which may have different lengths
and may be empty. We require an infinite output. The following
form lets us transfer a lower bound to any such description.

\begin{theorem}\label{erasing}
Suppose that $y$ is a finite-window decoding of $x$ and that
\[
                   \liminf_n (p_x(n)-2n)=-\infty .
\]
Then $\rho(y)\le\rho(x)$. In particular this holds if $\rho(x)<2$.
The strict threshold $2$ is sharp, even for letterwise erasure.
\end{theorem}
\begin{proof}
Replace $x$ by its word of windows. This replaces $p_x(n)$ by
$p_x(n+w-1)$, preserving both the hypothesis and $\rho$.
It suffices to work with a letterwise map $\psi$. If $y$ is
ultimately periodic the assertion is immediate. Otherwise $x$
also fails to be ultimately periodic.

We give a direct uniform averaging argument on the recurrent
graphs, related to the unique ergodicity results of
Boshernitzan \cite{Bo} and Ormes and Pavlov \cite{OP}.
As in Section~\ref{powers}, the recurrent graphs of $x$ are
strongly connected and the recurrent counts $p_*(n)$ increase
by at least one at each step. At arbitrarily large $n$,
\[
          p_*(n+1)-p_*(n)=1,\qquad p_*(n)<2n .
\]
Indeed use new negative records of $p_*(n+1)-2(n+1)$.
At each such $n$ there is just one vertex $u$ with two outgoing
edges. Every simple directed cycle visits $u$, since a cycle
avoiding it has no exit. Its length $d$ is at most $p_*(n)<2n$.

Give each letter $c$ the weight $|\psi(c)|$.
Let $m_k,M_k$ be the minimum and maximum mean weight of a length-$k$
factor of $x$. Their limits $m,M$ exist by superadditivity of
$km_k$ and subadditivity of $kM_k$. For fixed $n$, these limits
lie between the smallest and largest cycle means in its recurrent
graph, weighting a vertex by its first letter. Indeed a long walk
decomposes into simple cycles and a bounded remainder. The initial
part before the walk reaches the recurrent graph is bounded for
fixed $n$.

Fix $k\le n$. Read any simple cycle periodically. Its mean
weight is the average of the means on its cyclic $k$-windows,
which are all factors of $x$ since $k\le n$. The cyclic word
contains $u$. Each of the $n-k+1$ windows inside this copy of
$u$ can be given mass $1/(3n)$ from the cyclic distribution.
Indeed a single phase accounts for at most $\lceil n/d\rceil$
of these windows and $d\lceil n/d\rceil\le 3n$. This part of
the distribution is common to every cycle. Consequently
\[
         M-m\le\left(1-\frac{n-k+1}{3n}\right)(M_k-m_k).
\]
Taking $n\to\infty$ along the selected lengths and then $k\to\infty$
gives $M=m=\lambda$. Thus the image lengths have a uniform mean.

If $\lambda=0$, arbitrarily long strings of erased letters occur.
Merge these letters into one new symbol $Z$, keeping every
other letter distinct. The resulting word still decodes to $y$
and its complexity has not increased. At a sufficiently large
length with recurrent increment one for this word, $Z^n$ has
a loop and an exit, since arbitrarily long runs and infinitely
many nonerased letters occur. Therefore it is the only branch.
Apart from a finite prefix the walk consists of this loop and
copies of a single excursion back to $Z^n$. Read the appended
letters on the edges. The loop is erased and every excursion
has the same image, making $y$ ultimately periodic. This is a
contradiction. Hence $\lambda>0$ and Lemma~\ref{code} applies.

For sharpness take a binary word containing every finite binary
word infinitely often. Place its successive letters at positions
$N_i=2^{2^i}$ in a word filled elsewhere with $Z$. Erasure of
$Z$ gives complexity $2^n$. The input has exactly $2n+1$ length-$n$
factors with at most one non-$Z$ letter. If $N_k-N_{k-1}<n
\le N_{k+1}-N_k$, a factor with at least two such letters
must start at or before $N_{k-1}=o(n)$. Thus the input has
$p(n)/n\to2$.
\end{proof}

\section{Application to Rule 30}\label{rule}

Let $X_i(t)\in\{0,1\}$ evolve by
\[
  X_i(t+1)=X_{i-1}(t)\mathbin{\mathrm{xor}}
                        (X_i(t)\lor X_{i+1}(t)),\qquad i\in\mathbb Z .
\]
Suppose the initial row has a leftmost one. For a fixed site $i$ record
\[
        v_t=\bigl(X_i(t),\,X_i(t)\lor X_{i+1}(t)\bigr)
                   \in\{(0,0),(0,1),(1,1)\}.
\]
For the single seed at the center, Lowry and OpenAI Codex \cite{Lowry}
gave the reconstruction below and obtained the lower bound $4/3$
using \cite{BKK}. Here an additive improvement in the reconstruction
bound excludes the exceptional value $\kk$.

\begin{lemma}\label{edge}
In rows of ages tending to infinity, written with their leftmost
one at position zero, no limit on finite windows is eventually
periodic to the right.
\end{lemma}
\begin{proof}
We use the moving-edge marker of \cite{Marker}. From age 26
onward every row contains $010$ within $[0,19]$ in these
coordinates. Here are the small finite checks for completeness.
Encode the first $b$ bits with the western bit least significant.
One step acts by
\[
 Q_b(z)=\big((4z)\mathbin{\mathrm{xor}}(z\mathbin{\mathrm{or}}2z)\big)
                \bmod 2^b
\]
with bitwise operations. Lower bits evolve independently of higher
ones. Starting with all odd eight-bit words, take the set of images
under $Q_8^8$. Twice extend all current words by six arbitrary high
bits, applying the indicated iterate after each extension. The sets
obtained are
\[
\begin{array}{c|r|l}
\text{iterate}&\text{inputs}&\text{images}\\ \hline
 Q_8^8 &128&19,\ 123\\
 Q_{14}^8 &128&5755,\ 10003,\ 13179,\ 14867\\
 Q_{20}^{10} &256&124691,\ 291707,\ 866835,\ 759419 .
\end{array}
\]
The four final words contain $010$ centered at positions $4,18,4,12$
respectively. Applying the calculation to the last 26 steps suffices.

Pass to a diagonal subsequence to obtain a limiting row and all
its past rows, each centered at its own moving edge. All are zero
at negative coordinates, one at zero, and have the indicated marker.
For convenience write $Y_t(j)$ for the bit at coordinate $j-2t$
in the row $t$ steps into the past. Its edge now lies at $2t$.
For $y=Y_t$ and $x=Y_{t+1}$, the backward equation is
\[
             x_j=y_j\mathbin{\mathrm{xor}}(x_{j+1}\lor x_{j+2}).
\]
Suppose $y$ is periodic from $D\ge0$ onwards with period $p>0$.
Then $x$ is periodic from $D$ onwards with period $12p$.
Indeed for each $j\ge D$ the pairs
$(x_{j+kp},x_{j+kp+1})$, $k\ge0$, are obtained from the next
pair by the same map on four states, scanning $p$ letters
backwards. Every pair is in the image of all iterates of this
map. On this intersection the map is a permutation whose cycle
lengths divide $12$. This proves the claim.

Once $2t\ge D$, the period $p$ itself works for $x$. The periodic
part of $y$ contains $010$ arbitrarily far to the right. If it
occurs at $j,j+1,j+2$, the backward equation forces $x_j=1$ and
$x_{j-1}=1-y_{j-1}$ independently of the initial pair. Thus scans
one period apart agree from there to the left throughout the
periodic part. If $Y_0$ had an eventually periodic tail, we could
first propagate its period until $2t\ge D$ and then keep a fixed
period $P$ for all further past rows. For large $t$ this equates
the zero at $2t-P$ with the one at $2t$, a contradiction.
\end{proof}

\begin{proposition}\label{later}
The observation satisfies $R_v(n)-n\to+\infty$.
\end{proposition}
\begin{proof}
Discard a fixed prefix so the leftmost one is initially $h\ge0$
sites west of $i$. The edge moves west one site per step. The
second component at time $t$ and the first at $t+1$ give
$X_{i-1}(t)$ by exclusive or. Iterating, an $n$-word gives the
initial cells at distances $0,\ldots,n-1$ west of $i$. Indeed
the two eastern inputs and next-time value needed for each
further column are known throughout the shortened interval.

Consider equal words of length $n\to\infty$ at $u<t$. In the
later row the reconstructed interval begins at distance
$D=h+t-n+1$ east of its leftmost one. Necessarily $D>0$, since
otherwise the later edge would be in the interval and white in
the earlier row. Suppose $t-n$ stays bounded above. Pass to a
subsequence with $D$ fixed. The later row is zero at distances
$D,\ldots,t-u-1$ east of the edge, by comparison with the earlier
row. If $t-u\to\infty$ this gives a limiting row eventually zero,
contradicting Lemma~\ref{edge}.

It remains to treat a fixed lag $p=t-u$. The common $n$-word
is $p$-periodic by overlap. Extend it periodically in time and
perform the same reconstruction. If $c_j$ denotes the $p$-vector
at distance $j$ west, then $c_0,c_1$ are known and
\[
             c_{j+1}(s)=c_j(s+1)\mathbin{\mathrm{xor}}
                            (c_j(s)\lor c_{j-1}(s)),\quad j\ge1 ,
\]
with time indices modulo $p$. The pair of consecutive vectors
has at most $2^{2p}$ states, so the reconstructed spatial word
is periodic beyond a bounded distance west of $i$, with bounded
period. Its first $n$ cells agree with the later row at that age,
by the triangular reconstruction. Passing to a fixed period
subsequence gives a limiting row periodic from $D$ eastwards,
again impossible. Discarding a fixed prefix does not affect
divergence of the delay, since one may trim that many letters
from both copies in a match.
\end{proof}

\begin{corollary}\label{ruleapp}
At every fixed site $\rho(v)\ge5/3$. The same bound holds for
the pair of adjacent columns and for any finite-alphabet word
from which a tail of $v$ is decoded by a finite window, even
with variable output lengths and erasures.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{additive} and Proposition~\ref{later}. A source
of slope below $5/3$ would contradict Theorem~\ref{erasing},
since deleting a finite prefix changes complexity by at most
a constant. The adjacent pair gives a one-letter decoding.
\end{proof}

For example, if the center were eventually periodic, one could
record as one symbol per period the eastern bits at just
those phases where the center is zero. The symbol expands to
the full period of observations, so this record would still have
upper complexity ratio at least $5/3$. The eventual periodicity
of the center alone remains open. The binary examples of
Section~\ref{delay} establish sharpness for the delay condition.
They need not occur as Rule~30 observations.

\subsection*{Contributions and verification}
The author directed the investigation and posed the question of
the optimal constant for words without early repetitions.
OpenAI Codex developed the construction,
proofs and finite calculations, and drafted the manuscript.
The application combines the reconstruction of \cite{Lowry} and
the moving-edge marker of \cite{Marker} with the classification.

The supplement contains two checks of Lemma~\ref{finite}, by
integer operations on cones and by linear real arithmetic, and
the moving-edge computation in Lemma~\ref{edge}. A review by Claude identified
a spacing issue in an earlier proof of Proposition~\ref{bounded},
corrected by enlarging the second window.

\paragraph{Formal verification of the Rule 30 result.}
After the first posting, OpenAI Codex formalized
Corollary~\ref{ruleapp} in full in Lean~4.35.0, including the
decoder clause with erasures. The
\href{https://github.com/cappallo/rule30-five-thirds/tree/87a7c438d011fc3d81394246e0d9c8920b57cf40}{proof and build instructions}
include a \href{https://github.com/cappallo/rule30-five-thirds/blob/87a7c438d011fc3d81394246e0d9c8920b57cf40/Audit.lean}{short statement}
that spells out the evolution, factor count and upper limit.
The proof establishes the lower bound for diverging additive
delay directly and proves the transfer needed here. It uses only
propositional extensionality, classical choice and quotient soundness
as axioms. The full classification in Theorem~\ref{main} remains
outside the scope of this formalization.

\appendix
\section{Reproducing the finite elimination}\label{algorithm}

This appendix specifies an algorithm for the three small
feasibility calculations. It can also be replaced by exact
linear arithmetic with disjunctions using the rules in
Section~\ref{calc}. These are existential tests over the
rationals since each individual branch has rational linear
constraints.

\subsection*{Representing cones}
Adjoin a seventh nonnegative coordinate $e$. Replace each
strict inequality $u>0$ by $u\ge e$. A finite system of
homogeneous strict and weak inequalities is feasible precisely
when the new system has a point with $e>0$. Initialize with the
seven coordinate rays of the nonnegative orthant. Each ray
carries the set of inequalities on which it is tight, including
coordinate bounds. Use the following operations.

\begin{enumerate}
\item To impose $F\ge0$, retain rays with $F\ge0$, marking the
new equality on the zero rays. For every pair $x,y$ with
$F(x)>0>F(y)$, take
\[
                  F(x)y-F(y)x .
\]
Its tight set consists of the intersection of the two old tight
sets together with the new equality. Use just the pairs for
which no third ray has a tight set containing that intersection.
Divide a new vector by the gcd of its coordinates if desired.
Discard the branch if no ray has $e>0$.
\item To adjoin a free nonnegative variable, extend the old
rays with zero and add its coordinate ray, tight on all the
old inequalities. To update coordinates by a linear formula,
apply the formula to every ray while keeping its old tight set.
\item To apply a maximum of two linear forms, compare them on
the rays. If one dominates throughout use that one. Otherwise
cut on the two closed half-spaces and apply the corresponding
formula on each branch.
\end{enumerate}

For justification, regard each ray as living in the space of
the initial coordinates and all free variables introduced along
its branch. The state coordinates are linear functions of these
variables. Thus retaining the tight sets amounts to working in
the original space throughout, even if two states have the same
image. At a cut, each new extreme ray is the intersection of
the cutting plane with a two-dimensional face. Indeed a point
in the relative interior of a face of dimension at least three
cannot become extreme by imposing just one equality. The common
tight inequalities of two extreme rays specify their smallest
common face. It is two-dimensional exactly when there is no
third extreme ray in it, since the cones are pointed. These
observations prove the rule in item 1. All operations can be
done with integers. Inequalities tight on no current ray can
be forgotten.

\subsection*{Order of the enumeration}
For precision, the following order reproduces the branch counts
in Lemma~\ref{finite}. Use separate copies of the initial cone
for each flag. Impose \eqref{state}, then recursively apply the
following operations, counting a surviving branch once on entry
to each depth. A discarded branch has no descendants.
\begin{enumerate}
\item Select each symbol allowed by the filter in the proof of
Lemma~\ref{finite}. For $\mathrm S,\mathrm L$ branch on $L=q$
or a fresh coordinate $L\ge2q$. In the other cases $L$ is fixed.
\item For a move, test the old flag and the listed match
inequalities, then apply the strict cost in \eqref{moved}.
For an unchanged cutoff apply the cost in \eqref{plain}.
Use the arguments of each maximum in the order printed.
Specifically, for a disjunction $F_1>0$ or $\cdots$ or $F_j>0$,
branch on $F_i\ge e$ with $F_k\le0$ for $k<i$.
This retains a representative of every strictly feasible
branch by choosing the first positive form and taking $e$
small enough.
\item For an unchanged cutoff take all the allowed rows of
the first-pair table consistent with the old flag. For $QQ$
use a fresh nonnegative $f$ in the indicated interval. Keep
both alternatives of the weak disjunction for different types,
even on overlap. Impose the listed match inequalities.
\item Split for the maximum defining $h'$ by item 3 above,
using either formula on an identically zero argument. For
$\mathrm u,\mathrm v$ take both branches of \eqref{four}.
The first imposes the requirement of second type $A$ on
the next initial pair, while the second imposes the inequality
and leaves that pair free. Enforce an incoming requirement
only on the current first pair, including $QQ$ for $\mathrm j$
and $PQ$ for $\mathrm u,\mathrm v$. Apply the linear state
update, impose \eqref{state} with the new flag and recurse to
the specified depth.
\end{enumerate}

\end{document}